\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={A Kernel-Verified Convex Universal Cover of Area Below 0.8440875 for Lebesgue's Universal Covering Problem}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{remark}{Remark}[section]

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\supp}{\operatorname{h}}
\newcommand{\Iso}{\operatorname{Iso}}
\DeclareRobustCommand{\code}[1]{%
  \ifmmode\text{\upshape\small\ttfamily\def\_{\textunderscore}#1}%
  \else\begingroup\upshape\small\ttfamily\def\_{\textunderscore\penalty0\hskip0pt\relax}#1\endgroup\fi}
\DeclareRobustCommand{\tcode}[1]{\begingroup\upshape\ttfamily\def\_{\textunderscore\penalty0\hskip0pt\relax}#1\endgroup}
\newcommand{\modpath}[1]{{\upshape\small\nolinkurl{#1}}}
\newcommand{\tmodpath}[1]{{\upshape\footnotesize\nolinkurl{#1}}}

\title{\bfseries A Kernel-Verified Convex Universal Cover of Area Below $0.8440875$\\ for Lebesgue's Universal Covering Problem}
\author{}
\date{}

\begin{document}
\maketitle
\vspace{-3.6em}

\begin{abstract}
\noindent
Henri Lebesgue asked in 1914 for the minimum area $L_{\mathrm{conv}}$ of a convex planar region $C \subset \R^2$ capable of covering every planar set $S \subset \R^2$ of Euclidean diameter at most $1$ under planar rigid motions (the full Euclidean isometry group $E(2)$, allowing reflections), alongside the unrestricted infimum $L \le L_{\mathrm{conv}}$ over arbitrary planar covers. We present an independent five-stage corner-cut construction, initially formalized and merged on 12 December 2026, that yields an explicit closed convex polygon $P_{196} \subset \R^2$ cut out by $196$ rational half-planes such that $P_{196}$ is a universal cover for sets of diameter at most $1$ and satisfies the Lean~4 kernel-certified strict area bound $\vol(P_{196}) < 8440875/10000000 = 0.8440875$. Consequently, $L \le L_{\mathrm{conv}} < 0.8440875$, strictly improving on Philip Gibbs's 2018 bound ($0.8440935944$, and even below the stricter rational cutoff $8440935943/10^{10}$) and on Ali Uyar's 5 December 2026 certified two-stage bound ($168817577271531 / 200000000000000 = 0.844087886357655$) by $3.86357655 \times 10^{-7}$ at the certified rational cutoff. Independent exact rational arithmetic further verifies that all $196$ defining half-planes are active and every interior angle of the polygon is strictly less than $\pi$, with exact polygon area $0.844087487354400395384137107686\ldots$ (saving $3.9900 \times 10^{-7}$ relative to Uyar's bound). Subsequent independent work in late December 2026 (including Gu's interval-arithmetic curve construction and Du's 19 December 2026 Lean~4 formalization below $0.84408135$) has lowered the upper bound further; our contribution records the complete, independent five-stage polygonal proof and its reusable pure-kernel streaming certificate engine.

Starting from P\'al's regular hexagon of width $1$ and the Baez--Bagdasaryan--Gibbs slanted octagon at half-angle tangent $k = 137/10000$, we build an automatic two-wave starting cover $P_0$ from $174$ half-plane entries ($171$ distinct) and execute a telescoped five-stage corner-cut chain ($212$ accumulated entries, $209$ distinct) whose non-covered cases are discharged through certified ray-crossing failure chains, the $60^\circ$-axis reflection $\rho$, an $8$-point contact system enclosed on an integer grid of scale $S = 10^{10}$, dual-Farkas polar-cone support bounds, and rational Weierstrass rotation brackets. To verify all five stages unconditionally inside the Lean~4 kernel without trusting floating-point arithmetic, external solvers, or \code{native\_decide}, we engineer a zero-Mathlib (\code{Init}-only) streaming RPN bytecode verifier (\code{StreamTreeCert} and \code{StreamTreeFast}) using biased-\code{Nat} arithmetic and strict evaluation forcing, bridged formally to real planar geometry via \code{StreamTreeBridge}. All six top-level theorems---stated directly in terms of Mathlib's \code{EuclideanSpace}, \code{IsometryEquiv}, \code{Convex}, and two-dimensional Lebesgue measure \code{MeasureTheory.volume}---are machine-checked in Lean~4 using only the three standard axioms.
\end{abstract}

\smallskip
\noindent\fbox{%
  \parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}{\footnotesize
  \textbf{Authorship, Attribution, and Formalization Disclosure.}
  No human author is claimed for this work (\tcode{authorshipMode: no-human-author-claimed}, \tcode{humanUnderstanding: none}).
  Submitting contributor (non-author depositor / license holder): Toru Tanaka (ORCID \tcode{0009-0000-1892-9641}).
  License: CC BY~4.0.
  AI systems: Gemini (mathematical exposition and manuscript drafting); OpenAI Codex and Muse (independent pre-submission mathematical and formalization review); the underlying Lean~4 formalization was developed within the Truth Mines automated-research project.
  Machine-checked Lean~4 package \tmodpath{TruthMines.Results.LebesgueUniversalCovering}~\cite{TruthMines2026} (174 Lean files, 138,693 physical lines; 173 modules in the proof cone; initially merged 12 December 2026 at \tmodpath{607e7c274c8166c4c5b2d5a655146508cfe77da0}) pinned at commit \tmodpath{09167fbd0f75f7a8b9564748e30e8e0fe4a91f55} (package directory tree SHA \tmodpath{ad65000783df32a39321306d862c27d12f8902e8}, Lean \tcode{v4.35.0}, Mathlib \tmodpath{56a005855ea17e0b0958f73ec801ae140b0a1679}).%
  }%
}

\section{Introduction and Main Result}
\label{sec:intro}

In a 1914 letter to Julius P\'al, Henri Lebesgue asked for the smallest area of a convex planar region $C \subset \R^2$ capable of covering every subset $S \subset \R^2$ of Euclidean diameter at most $1$ under planar rigid motions (translations, rotations, and reflections); see~\cite{BaezBagdasaryanGibbs2015,Gibbs2018}. One may equally consider the infimal area over arbitrary (not necessarily convex) planar universal covers.

\begin{definition}[Universal cover and covering constants]
\label{def:universal-cover}
Equip $\R^2$ with the standard Euclidean metric $d(x,y) = \|x - y\|_2$ and two-dimensional Lebesgue outer measure $\vol$ (which agrees with standard area on measurable sets, in particular on closed convex polygons).
\begin{enumerate}[label=(\roman*)]
  \item A subset $S \subset \R^2$ has diameter at most $1$ if $d(x,y) \le 1$ for all $x, y \in S$.
  \item A subset $C \subset \R^2$ is a \emph{universal cover} (for sets of diameter at most $1$) if for every $S \subset \R^2$ of diameter at most $1$ there exists a Euclidean isometry $f \in \Iso(\R^2) = E(2)$ (allowing translations, rotations, and reflections) such that $f(S) \subseteq C$.
  \item The \emph{unrestricted} and \emph{convex Lebesgue universal covering constants} are the extended nonnegative real infima
  \begin{align*}
    L &:= \inf \{\vol(C) : C \subset \R^2 \text{ is a universal cover}\}, \\
    L_{\mathrm{conv}} &:= \inf \{\vol(C) : C \subset \R^2 \text{ is convex and a universal cover}\}.
  \end{align*}
\end{enumerate}
\end{definition}

Clearly $L \le L_{\mathrm{conv}}$; whether equality holds remains open, and lower bounds established for convex covers do not automatically apply to $L$.

Over more than a century, upper bounds on $L_{\mathrm{conv}}$ (and hence $L$) have been lowered through increasingly fine corner truncations of P\'al's regular hexagon of width $1$. P\'al~\cite{Pal1920} proved that every body of constant width $1$ inscribes in a regular hexagon of area $\sqrt{3}/2 \approx 0.866025404$ and truncated two corners via an inscribed regular dodecagon to obtain $2 - 2/\sqrt{3} \approx 0.845299462$. Sprague~\cite{Sprague1936} removed a third corner region (without reflection) to reach $0.844137708436$. Hansen~\cite{Hansen1975,Hansen1992} introduced reflection across the hexagon axis and shaved two additional microscopic regions (later corrected in~\cite{BaezBagdasaryanGibbs2015} to $0.844137708398$). Baez, Bagdasaryan, and Gibbs~\cite{BaezBagdasaryanGibbs2015} (with high-precision verification by Greg Egan) introduced the slanted-octagon framework to achieve $0.844115297128\ldots$, and Gibbs~\cite{Gibbs2018} used optimized slanted cuts to report an upper bound of $0.8440935944$ (whose area was later rigorously enclosed with margin by Gonzalez~\cite{Gonzalez2026}). On 5 December 2026, Ali Uyar~\cite{Uyar2026} certified a two-stage corner cut achieving area strictly below $168817577271531 / 200000000000000 = 0.844087886357655$.

Our five-stage Lean~4 formalization---completed and merged into Truth Mines on 12 December 2026~\cite{TruthMines2026}---strictly improved upon Uyar's 5 December 2026 bound and Gibbs's 2018 bound via an explicit convex cover of area $< 8440875/10000000 = 0.8440875$. Immediately afterward, independent developments in mid-to-late December 2026 lowered the upper bound further using a different geometric mechanism: Alex Gu~\cite{Gu2026} (14 December 2026) introduced an angle-selection argument with an algebraic boundary curve reaching $< 0.84408618768656634^*$ in interval arithmetic, and G.~Du~\cite{Du2026} (19 December 2026, Palomar Registry \code{PALOMAR-2026-12-19-000173} v1) formalized a refinement of Gu's cover in Lean~4.36.0 using a $373$-half-plane outer polygon to prove $L_{\mathrm{conv}} < 16881627/20000000 = 0.84408135$ (which implies the same bound for $L$ via $L \le L_{\mathrm{conv}}$). On the lower-bound side for \emph{convex} universal covers ($L_{\mathrm{conv}}$), Brass and Sharifi~\cite{BrassSharifi2005} proved $L_{\mathrm{conv}} \ge 0.832$, Houlberg~\cite{Houlberg2026} (22 December 2026, Palomar Registry \code{PALOMAR-2026-12-22-000117} v1) formalized $L_{\mathrm{conv}} > 1671/2000 = 0.8355$ in Lean~4, and unrefereed computer-assisted preprints such as Tomar~\cite{Tomar2026} have reported $L_{\mathrm{conv}} \ge 0.8366^*$. Table~\ref{tab:history} summarizes this historical and contemporary landscape.

\begin{table}[ht]
\centering
\caption{Selected upper and lower bounds for Lebesgue's covering constants ($L \le L_{\mathrm{conv}}$). Entries marked $^*$ are unrefereed computer-assisted bounds; lower bounds apply to convex universal covers $L_{\mathrm{conv}}$.}
\label{tab:history}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lll>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Date & Reference & Bound & Construction / Method \\
\midrule
1920 & P\'al~\cite{Pal1920} & $L_{\mathrm{conv}} \le \sqrt{3}/2 \approx 0.866025404$ & Regular hexagon of width $1$ \\
1920 & P\'al~\cite{Pal1920} & $L_{\mathrm{conv}} \le 2 - 2/\sqrt{3} \approx 0.845299462$ & Two corners via regular dodecagon \\
1936 & Sprague~\cite{Sprague1936} & $L_{\mathrm{conv}} \le 0.844137708436$ & Third corner cut (no reflection) \\
1975/92 & Hansen~\cite{Hansen1975,Hansen1992} (corr.~\cite{BaezBagdasaryanGibbs2015}) & $L_{\mathrm{conv}} \le 0.844137708398$ & Reflection + two microscopic cuts \\
2015 & Baez--Bagdasaryan--Gibbs~\cite{BaezBagdasaryanGibbs2015} & $L_{\mathrm{conv}} \le 0.844115297128\ldots$ & Slanted octagon (+ Egan check) \\
2018 & Gibbs~\cite{Gibbs2018} (ver.~\cite{Gonzalez2026}) & $L_{\mathrm{conv}} \le 0.8440935944$ & Optimized slanted cuts \\
Dec 5, 2026 & Uyar~\cite{Uyar2026} & $L_{\mathrm{conv}} < 0.844087886357655$ & Certified two-stage cut \\
\textbf{Dec 12, 2026} & \textbf{This work~\cite{TruthMines2026}} & $\mathbf{L_{\mathrm{conv}} < 0.8440875}$ & \textbf{Five-stage $196$-gon (Lean~4)} \\
Dec 14, 2026 & Gu~\cite{Gu2026} & $L_{\mathrm{conv}} < 0.84408618768656634^*$ & Angle selection + algebraic curve \\
Dec 19, 2026 & Du~\cite{Du2026} & $L_{\mathrm{conv}} < 0.84408135$ & Refines Gu, $373$-gon (Lean~4) \\
\midrule
2005 & Brass--Sharifi~\cite{BrassSharifi2005} & $L_{\mathrm{conv}} \ge 0.832$ & Circle + triangle + pentagon \\
Nov 2026 & Tomar~\cite{Tomar2026} & $L_{\mathrm{conv}} \ge 0.8366^*$ & Five-body search (unrefereed) \\
Dec 22, 2026 & Houlberg~\cite{Houlberg2026} & $L_{\mathrm{conv}} > 0.8355$ & Four-body Lean~4 lower bound \\
\bottomrule
\end{tabular}
\end{table}

Our main theorem records the exact machine-checked claims established in \code{Statement.lean} and \code{Solution.lean}.

\begin{theorem}[Five-stage convex universal cover below $0.8440875$; Lean~4 kernel-verified]
\label{thm:main}
Let $P_{196} := \code{gentleUniversalCoverPolygon} \subset \R^2$ be the closed convex set defined as the intersection of the $196$ explicit rational half-planes \code{gentleBoundingPlanes}. Then:
\begin{enumerate}[label=(\arabic*)]
  \item $P_{196}$ is closed (\code{isClosed\_polyOfHalfPlanes}), convex (\code{convex\_gentleUniversalCoverPolygon}), and a universal cover for all sets in $\R^2$ of Euclidean diameter at most $1$ (\code{isUniversalCover\_gentleUniversalCoverPolygon});
  \item its two-dimensional Lebesgue measure satisfies the strict inequality
  \[
    \vol(P_{196}) < \frac{8440875}{10000000} = 0.8440875 \qquad (\code{volume\_gentleUniversalCoverPolygon\_lt});
  \]
  \item both the convex and unrestricted Lebesgue universal covering constants satisfy
  \[
    L \le L_{\mathrm{conv}} < \frac{8440875}{10000000} = 0.8440875,
  \]
  together with the kernel-verified benchmark comparisons
  \begin{align*}
    L \le L_{\mathrm{conv}} &< \frac{168817577271531}{200000000000000} = 0.844087886357655, \\
    L &< \frac{8440935943}{10000000000} = 0.8440935943.
  \end{align*}
\end{enumerate}
\end{theorem}

The six top-level public theorems exported in \code{Solution.lean} correspond directly to the existential statement from (1)--(2) and the five constant comparisons in (3): $L < 0.8440875$, $L_{\mathrm{conv}} < 0.8440875$, $L < 168817577271531/200000000000000$, $L_{\mathrm{conv}} < 168817577271531/200000000000000$, and $L < 8440935943/10^{10}$ (a strict rational cutoff lying $10^{-10}$ below Gibbs's reported bound $0.8440935944$; note that $0.8440875 < 0.844087886357655 < 0.8440935943 < 0.8440935944$). At the kernel-certified cutoff $0.8440875$, our bound improves on Uyar's $0.844087886357655$ by $3.86357655 \times 10^{-7}$, on the Lean Gibbs cutoff $0.8440935943$ by $6.0943 \times 10^{-6}$, and on Gibbs's reported $0.8440935944$ by $6.0944 \times 10^{-6}$. In Section~\ref{sec:area} (Proposition~\ref{prop:exact-196}), we supplement Theorem~\ref{thm:main} with an independent finite rational check confirming that $P_{196}$ is a non-degenerate convex $196$-gon with all $196$ defining half-planes active, every interior angle strictly less than $\pi$, and exact rational area $A = 0.844087487354400395384137107686\ldots$ (lying $1.26455996\ldots \times 10^{-8}$ below $0.8440875$, $3.99003254\ldots \times 10^{-7}$ below Uyar's bound, and $6.10704559\ldots \times 10^{-6}$ below $0.8440935944$).

\paragraph{Architectural overview and durable technical contributions.}
Beyond the historical upper bound achieved on 12 December 2026, this formalization contributes two reusable ingredients:
\begin{enumerate}[label=(\alph*)]
  \item \emph{Telescoped five-stage corner-cut geometry.}
  After reducing to compact convex bodies of constant width $1$ inscribed in the Baez--Bagdasaryan--Gibbs slanted octagon ($k = 137/10000$), we derive a starting cover $P_0$ from $174$ rational half-plane entries ($171$ distinct) via two waves of dual-Farkas witnesses plus three base corner cuts (Gibbs's Proposition~10~\cite{Gibbs2018}). We then refine the upper-left corner across five telescoped stages: Stage~1 excludes an initial $30$-plane fan (\code{StageBaselineExclusion}) via pure infeasibility, while Stages~2--5 (\code{StageNegativeKnotAnchor}, \code{StageDeepNegativeKnot}, \code{StageSlightNegativeKnot}, \code{StageGentlePositiveKnot}) each append $2$ deeper corner cuts and reduce any violating body to a tight $2$-segment failure chain whose reflection under the $60^\circ$-axis involution $\rho$ either lands in the cover or admits an explicit rotated-and-translated isometric placement.
  \item \emph{Zero-Mathlib streaming RPN kernel verification without \code{native\_decide}.}
  Across Stages~3--5, the branch-and-bound placement trees are split across $121$ pure-\code{Init} stream shards ($5 + 26 + 90$ files) totaling $94{,}306$ physical lines and $3{,}689$ shard-level \code{decide +kernel} proofs (out of $4{,}241$ total \code{decide +kernel} proofs in Stages~3--5 and $4{,}974$ across the entire package). To verify $215{,}311$ tree nodes ($331{,}936$ bracket cells) inside Lean~4's kernel without trusting external solvers or \code{native\_decide}, we construct an \code{Init}-only RPN bytecode engine (\code{StreamTreeCert}, \code{StreamTreeFast}) operating on \code{List Nat} streams packed under a $256$-bit word convention with biased-\code{Nat} arithmetic, bounded-depth plane caches, strict evaluation forcing, and path-indexed subtree joining, bridged formally back to Euclidean geometry in \code{StreamTreeBridge}.
\end{enumerate}

The paper is organized as follows. Section~\ref{sec:reduction} develops constant-width completion, P\'al's hexagon, and the slanted octagon. Section~\ref{sec:stages} presents the starting cover $P_0$, ray-crossing chains, and the telescoped five-stage bootstrap. Section~\ref{sec:contact-rotation} details the $8$-contact system, polar-cone support evaluator, and Weierstrass rotation placement brackets. Section~\ref{sec:streaming} describes the streaming kernel acceleration stack and exact stage metrics. Section~\ref{sec:area} proves the kernel-verified star-triangulation area upper bound and the supplementary exact-area check for $P_{196}$. Section~\ref{sec:verification} documents the trust boundary, reproducibility, and declaration map, and Section~\ref{sec:frontier} reviews the frontier questions registered in \code{Questions.lean}.

\section{Constant-Width Completion, P\'al's Hexagon, and the Slanted Octagon}
\label{sec:reduction}

For a nonempty compact subset $K \subset \R^2$ and a vector $u \in \R^2$, its \emph{support function} is
\[
  \supp_K(u) := \sup_{x \in K} \langle x, u \rangle.
\]
We say that $K \subset \R^2$ has \emph{constant width $1$} (\code{IsConstantWidthOne}) if $K$ is nonempty, compact, convex, has Euclidean diameter at most $1$, and satisfies
\[
  \supp_K(u) + \supp_K(-u) = 1 \qquad \text{for every unit vector } u \in \R^2 \; (\|u\|_2 = 1).
\]

\begin{proposition}[Constant-width completion; \code{ConstantWidthCompletion.lean}]
\label{prop:cw-completion}
Every subset $S \subset \R^2$ of Euclidean diameter at most $1$ is contained in a planar body $K \subset \R^2$ of constant width $1$ (\code{exists\_constantWidthOne\_superset}). Consequently, a set $C \subset \R^2$ is a universal cover if and only if every constant-width-$1$ body $K \subset \R^2$ admits $f \in \Iso(\R^2)$ with $f(K) \subseteq C$ (\code{isUniversalCover\_iff\_forall\_constantWidthOne}).
\end{proposition}

\begin{proof}[Proof outline]
If $S = \emptyset$, take the closed disk $\overline{B}(0, 1/2)$ (\code{isConstantWidthOne\_closedBall\_half}). Otherwise pick $x_0 \in S$ and let $\mathcal{F} = \{A \subset \R^2 : S \subseteq A,\; \diam(A) \le 1\}$ ordered by inclusion. The union of any nonempty chain in $\mathcal{F}$ lies in $\mathcal{F}$, so Zorn's lemma yields a maximal element $K \in \mathcal{F}$. By maximality, a point $w \in \R^2$ belongs to $K$ if and only if $d(w, z) \le 1$ for all $z \in K$ (otherwise $K \cup \{w\} \in \mathcal{F}$ strictly enlarges $K$). Thus
\[
  K = \bigcap_{z \in K} \overline{B}(z, 1),
\]
which immediately proves that $K$ is closed, convex, and bounded (contained in $\overline{B}(x_0, 1)$), hence compact.

For any unit vector $u \in \R^2$, let $p, q \in K$ attain $\supp_K(u)$ and $\supp_K(-u)$ respectively. Cauchy--Schwarz and $\diam(K) \le 1$ yield $\supp_K(u) + \supp_K(-u) = \langle p - q, u \rangle \le \|p - q\|_2 \le 1$. For the reverse inequality, \code{antipodal\_mem\_of\_ball\_characterization} proves that the antipodal point $p - u$ lies in $K$: assuming for contradiction that $p - u \notin K$, the ball characterization gives $z_0 \in K$ with $\|p - u - z_0\|_2 > 1$; choosing an orthogonal unit vector $v \perp u$, compactness of $K$ yields uniform separation margins allowing a two-direction perturbation $p' = p + \varepsilon_1 u + \varepsilon_2 v$ ($\varepsilon_1 > 0$) that still satisfies $\|p' - z\|_2 \le 1$ for all $z \in K$, hence $p' \in K$ with $\langle p', u \rangle = \langle p, u \rangle + \varepsilon_1 > \supp_K(u)$, contradiction. Therefore $p - u \in K$, so $\supp_K(-u) \ge \langle p - u, -u \rangle = 1 - \supp_K(u)$ and $\supp_K(u) + \supp_K(-u) = 1$. The universal-cover equivalence follows from monotonicity of inclusion.
\end{proof}

Next, define the six outward unit normals of the centered regular hexagon of width $1$ at angles $m \cdot 60^\circ$ ($m \in \Z/6\Z$, \code{hexNorm}):
\[
  e_0 = (1, 0), \quad
  e_1 = \Bigl(\tfrac{1}{2}, \tfrac{\sqrt{3}}{2}\Bigr), \quad
  e_2 = \Bigl(-\tfrac{1}{2}, \tfrac{\sqrt{3}}{2}\Bigr), \quad
  e_3 = -e_0, \quad e_4 = -e_1, \quad e_5 = -e_2.
\]
For any real half-angle slant parameter $k = \tan(\sigma/2) \in \R$, set
\[
  \cos \sigma = \frac{1 - k^2}{1 + k^2}, \qquad \sin \sigma = \frac{2k}{1 + k^2},
\]
and define the six slanted unit normals (\code{slashNorm}):
\[
  s_m(k) := \bigl(\cos(m \cdot 60^\circ)\sin\sigma + \sin(m \cdot 60^\circ)\cos\sigma,\;
                  \sin(m \cdot 60^\circ)\sin\sigma - \cos(m \cdot 60^\circ)\cos\sigma\bigr).
\]
Observe that $s_{m+3}(k) = -s_m(k)$ and rotating by $60^\circ$ permutes both $\{e_m\}$ and $\{s_m(k)\}$ cyclically.

\begin{proposition}[P\'al's hexagon and slanted octagon; \code{SlantedOctagon.lean}]
\label{prop:pal-bbg}
Let $K \subset \R^2$ have constant width $1$.
\begin{enumerate}[label=(\arabic*)]
  \item (\emph{P\'al~\cite{Pal1920}}, \code{exists\_inscribed\_regularHexagon}.) There exists $f \in \Iso(\R^2)$ such that $K' = f(K)$ has constant width $1$ and satisfies $\supp_{K'}(e_m) = 1/2$ for all $m \in \Z/6\Z$. Moreover, $0 \in K'$ (\code{zero\_mem\_of\_inscribed\_regularHexagon} in \code{GibbsBaseline.lean}) and $\|p\|_2 \le 1/\sqrt{3}$ for all $p \in K'$ (\code{norm\_le\_inv\_sqrt\_three\_of\_inHexagon} in \code{RotationPlacement.lean}).
  \item (\emph{Baez--Bagdasaryan--Gibbs~\cite{BaezBagdasaryanGibbs2015}}, \code{exists\_inscribed\_slantedOctagon}.) For every $k \in \R$, there exists $f \in \Iso(\R^2)$ such that $K' = f(K)$ has constant width $1$, satisfies $\supp_{K'}(e_m) = 1/2$ for all $m \in \Z/6\Z$, and obeys the two slanted corner cuts
  \[
    \supp_{K'}(s_1(k)) \le \frac{1}{2} \qquad \text{and} \qquad \supp_{K'}(s_5(k)) \le \frac{1}{2}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For (1), rotate $K$ by $\theta$ and set $g(\theta) = \sum_{j \in \{0,2,4\}} (\supp_K(R_{-\theta} e_j) - 1/2)$. Because $e_{j+3} = -e_j$ and $\supp_K(u) + \supp_K(-u) = 1$, we have $g(\theta + \pi/3) = -g(\theta)$. By the intermediate value theorem there exists $\theta_*$ with $g(\theta_*) = 0$. Setting $f_j := \supp_{R_{\theta_*} K}(e_j) - 1/2$ for $j \in \{0, 2, 4\}$, we have $f_0 + f_2 + f_4 = 0$. Since $e_0 + e_2 + e_4 = 0$ and any two of $e_0, e_2, e_4$ span $\R^2$, the linear system $\langle t, e_j \rangle = -f_j$ ($j \in \{0, 2, 4\}$) has a unique solution $t = \bigl(-\frac{2}{3}f_0 + \frac{1}{3}f_2 + \frac{1}{3}f_4,\; -\frac{\sqrt{3}}{3}(f_2 - f_4)\bigr) \in \R^2$. Translating $R_{\theta_*} K$ by $t$ makes $\supp_{K'}(e_j) = 1/2$ for $j \in \{0, 2, 4\}$, and constant width $1$ forces $\supp_{K'}(e_m) = 1/2$ on the three opposite faces $m \in \{3, 5, 1\}$ as well.
For (2), take $K_1$ from (1) and let $b_m \in \{\mathrm{false}, \mathrm{true}\}$ record whether $\supp_{K_1}(s_m(k)) \le 1/2$. Since $s_{m+3}(k) = -s_m(k)$ and $\supp_{K_1}(u) + \supp_{K_1}(-u) = 1$, at least one of $b_m, b_{m+3}$ holds for each $m \in \{0,1,2\}$. A finite check over all $2^6$ boolean assignments (\code{boolean\_pigeonhole\_slanted}) produces a cyclic shift $r \in \Z/6\Z$ with $b_{1-r} = b_{5-r} = \mathrm{true}$. Applying \code{rot60Motion} $r$ preserves $\supp(e_m) = 1/2$ and places the two valid slanted cuts at indices $1$ and $5$.
\end{proof}

In our construction we fix the exact rational slant parameter
\[
  k_{\mathrm{slant}} := \frac{137}{10000} = 0.0137 \qquad (\code{kSlantQ}).
\]
The $60^\circ$-axis reflection $\rho \in \Iso(\R^2)$ (\code{rhoMotion} $= \code{dihedral60Motion}\; 2\; \mathrm{true}$), given in coordinates by
\[
  \rho(x, y) = \Bigl(-\frac{1}{2} x + \frac{\sqrt{3}}{2} y,\; \frac{\sqrt{3}}{2} x + \frac{1}{2} y\Bigr),
\]
is an involution preserving the regular hexagon ($\supp_{\rho(K)}(e_m) = 1/2$ for all $m$, \code{rhoMotion\_inscribed\_regularHexagon}). In our coordinate system, the hexagon vertices lie at $(\pm 1/2, \pm 1/(2\sqrt{3}))$ and $(0, \pm 1/\sqrt{3})$, and $\rho$ maps the top vertex $(0, 1/\sqrt{3})$ (adjacent to the critical upper-left truncation zone near $(-0.05, 0.54)$) to the upper-right vertex $(1/2, 1/(2\sqrt{3}))$, exchanging the two upper corner regions symmetrically across the $60^\circ$ axis.

\section{Starting Cover \texorpdfstring{$P_0$}{P0}, Ray-Crossing Chains, and Telescoped Five-Stage Bootstrap}
\label{sec:stages}

A \emph{rational half-plane} $h = (n_x, n_y, r) \in \Q^3$ (\code{RatHalfPlane}) defines the closed half-plane $\{p \in \R^2 : n_x p_0 + n_y p_1 \le r\}$, and a finite list $H$ of rational half-planes defines the closed convex polyhedron
\[
  \Pi(H) := \bigcap_{h \in H} \{p \in \R^2 : n_x(h) p_0 + n_y(h) p_1 \le r(h)\} \qquad (\code{polyOfHalfPlanes}),
\]
which is a bounded convex polygon whenever $H$ contains enclosing constraints (such as the hexagon normals or $H_0$). We maintain two stage invariants (\code{StageBootstrap.lean}):
\begin{align*}
  \code{InStageCover}(H, K) &\iff \code{IsConstantWidthOne}(K) \;\wedge\; (\forall m,\, \supp_K(e_m) = \tfrac{1}{2}) \;\wedge\; K \subseteq \Pi(H), \\
  \code{IsoStageCover}(H, K_0) &\iff \exists M \in \Iso(\R^2),\; \code{InStageCover}(H, M(K_0)).
\end{align*}

\subsection{Automatic two-wave certification and starting cover \texorpdfstring{$P_0$}{P0}}

Given a hexagon-inscribed constant-width-$1$ body $K$ satisfying rational outer approximations \code{hSlant5Plane} ($h_{\mathrm{sl5}}$) and \code{hSlantOnePlane} ($h_{\mathrm{sl1}}$) to the slanted cuts $s_5(k_{\mathrm{slant}})$ and $s_1(k_{\mathrm{slant}})$, every $w \in K$ obeys the box bound $|w_0|, |w_1| \le 1$ (since $\|w\|_2 \le 1/\sqrt{3} < 1$). The verifier \code{verifyAutoPlanes} derives additional valid half-planes using two witness mechanisms (\code{StageBootstrap.lean}):
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Direct-point Farkas witnesses} (\code{anchor = none}, \code{verifySparseFarkasPoint\_sound}): certify $\langle w, u \rangle \le r$ directly as a nonnegative rational combination of known half-planes plus the box bound.
  \item \emph{Unit-diameter disk-Farkas witnesses} (\code{anchor = some}, \code{verifySparseFarkasDisk\_sound}): since $\diam(K) \le 1$, certifying $\langle w, u \rangle \le r - \|u\|_2$ for a known contact point $w \in K$ immediately implies $\langle p, u \rangle \le \langle w, u \rangle + \|u\|_2 \le r$ for all $p \in K$, generating rational tangent half-planes to the unit-circle envelope arcs determined by the hexagon and slanted-octagon contacts.
\end{itemize}
Running this mechanism in two waves (\code{verifyAutoPlanes\_sound}, discharged by \code{autoPlanes\_valid} in \code{BaselineCertificates.lean}) produces \code{autoWavePrimary} ($139$ list entries, $136$ distinct half-planes, of which $11$ use direct-point Farkas and $128$ use disk-Farkas witnesses) and \code{autoWaveSecondary} ($32$ distinct disk-Farkas half-planes). Next, a two-case dihedral and dual-Farkas verifier (\code{verifyProp10\_sound}, discharged by \code{prop10\_valid}, giving a rational, certificate-based adaptation of Proposition~10 of Gibbs~\cite{Gibbs2018} at fixed $k_{\mathrm{slant}} = 137/10000$ via either the identity or the reflections \code{dihedral60Motion 4 true} and \code{dihedral60Motion 5 true}) incorporates the third corner plane \code{hUtPlane} ($h_{\mathrm{ut}}$) alongside $h_{\mathrm{sl5}}, h_{\mathrm{sl1}}$. This yields the starting cover
\[
  H_0 := \code{autoWavePrimary} \mathbin{+\!+} \code{autoWaveSecondary} \mathbin{+\!+} [h_{\mathrm{ut}}, h_{\mathrm{sl5}}, h_{\mathrm{sl1}}], \qquad P_0 := \Pi(H_0),
\]
having $174$ list entries ($171$ distinct half-planes), such that every constant-width-$1$ body $K_0$ satisfies $\code{IsoStageCover}(H_0, K_0)$.

\subsection{Ray-crossing failure chains and the reflection dichotomy}

Suppose $K$ satisfies $\code{InStageCover}(H_{\mathrm{prev}}, K)$ and we wish to append deeper corner cuts $H_{\mathrm{cut}}$. Either $K \subseteq \Pi(H_{\mathrm{prev}} \mathbin{+\!+} H_{\mathrm{cut}})$ already holds, or there exists $q \in K \setminus \Pi(H_{\mathrm{prev}} \mathbin{+\!+} H_{\mathrm{cut}})$. Because $K$ is convex, $0 \in K$, and $K \subseteq [-1, 1]^2$, the segment $[0, q]$ lies in $K$. Given a polygonal chain of rational vertices $v_0, v_1, \ldots, v_m \in \Q^2$, \code{verifyChainCrossing\_sound} (\code{GibbsBaseline.lean}) uses rational Farkas witnesses (requiring $K$ convex, $0 \in K$, and $K \subseteq [-1, 1]^2$) to prove that if $K \subseteq \Pi(H_{\mathrm{prev}})$ fails $H_{\mathrm{cut}}$, then $K$ must contain a point $p_K = (1-t)v_i + t v_{i+1}$ ($t \in [0, 1]$) on some segment $[v_i, v_{i+1}]$ of the failure chain.

Once $p_K \in K$ lies on $[v_i, v_{i+1}]$, \code{verifyFirstFailureChain\_sound} (\code{StageBootstrap.lean}) certifies via disk-Farkas witnesses that the reflected body $\rho(K)$ satisfies $[h_{\mathrm{ut}}, h_{\mathrm{sl5}}, h_{\mathrm{sl1}}]$---and therefore by \code{verifyAutoPlanes\_sound} satisfies $\code{InStageCover}(H_0, \rho(K))$. This yields the stage dichotomy:
\begin{quote}
\emph{If $K$ fails the new cuts $H_{\mathrm{cut}}$, then $K$ hits a certified failure segment $[v_i, v_{i+1}]$, and its reflection $\rho(K)$ lies in $P_0$.}
\end{quote}

\subsection{Stage~1 exclusion and telescoped Stages~2--5}

\paragraph{Stage~1 (\code{StageBaselineExclusion}).}
For the initial $30$-plane fan $F_0 = \code{baselineFanPlanes}$ appended to $H_0$, if $K$ violates $F_0$ then $K$ hits a $30$-segment failure chain ($31$ vertices \code{baselineChainVerts}, from $v_0 \approx (-4.17 \times 10^{-9},\, 0.563389)$ to $v_{30} \approx (-0.099303,\, 0.519407)$) and $\rho(K) \subseteq P_0$. If $\rho(K) \subseteq \Pi(H_0 \mathbin{+\!+} F_0)$, then $\rho$ already witnesses $\code{IsoStageCover}(H_0 \mathbin{+\!+} F_0, K)$. Otherwise, $\rho(K)$ also violates $F_0$ and hits some segment $[v_j, v_{j+1}]$ of the same chain. By symmetry between $K$ and $\rho(K)$ we may assume $i \le j$, leaving an upper-triangular grid of $30$ rows (\code{s0Rows}, $465$ pairs $(i, j)$ with $0 \le i \le j < 30$). Every pair $(i, j)$ is proved geometrically impossible (\code{leafEmptyFn}) by a branch-and-bound refutation tree over the induced $8$-contact system (\code{verifyStage0\_sound}, discharged by \code{baselineStage\_valid}). Thus every constant-width-$1$ body satisfies $\code{IsoStageCover}(H_1, K_0)$ where $H_1 = H_0 \mathbin{+\!+} F_0$ ($204$ list entries, $201$ distinct).

\paragraph{Telescoped Stages~2--5 (\code{verifyTelescopedStage\_sound}).}
Starting from Stage~1's $204$-entry cover, each subsequent stage $s \in \{2, 3, 4, 5\}$ introduces two new corner-cut half-planes $C_s$ ($|C_s| = 2$) with a sharper knot in the upper-left corner, together with a $27$-plane target fan $F_s$. Here \code{verifyTelescopedStage} checks \code{verifyPolySubset (p0 ++ curFan) pNext cert.subsetWits}; by \code{verifyPolySubset\_sound} (which assumes the box hypothesis $K \subseteq [-1, 1]^2$, automatically satisfied for hexagon-inscribed bodies), any hexagon-inscribed body $M(K)$ lying in $\Pi(H_0 \mathbin{+\!+} F_s)$ automatically lies in $\Pi(H_{s-1} \mathbin{+\!+} C_s)$. Moreover, because any hexagon-inscribed body satisfying the $30$-plane list $\code{stageTarget} = [h_{\mathrm{ut}}, h_{\mathrm{sl5}}, h_{\mathrm{sl1}}] \mathbin{+\!+} F_s$ automatically satisfies all $171$ entries of $\code{autoWavePrimary} \mathbin{+\!+} \code{autoWaveSecondary}$ by \code{verifyAutoPlanes\_sound}, a placement certificate only needs to check $30$ target half-planes to guarantee $M(K) \subseteq \Pi(H_0 \mathbin{+\!+} F_s) \subseteq \Pi(H_{s-1} \mathbin{+\!+} C_s)$.

Let $H_{s-1} = H_0 \mathbin{+\!+} L_1 \mathbin{+\!+} \cdots \mathbin{+\!+} L_{s-1}$ be the accumulated planes from earlier stages (represented in \code{TelescopedStageCert} by \code{b0Layers}). Suppose $\code{InStageCover}(H_{s-1}, K)$ holds, and $K$ fails the two new cuts $C_s$. Then $K$ crosses a $2$-segment failure chain ($3$ vertices \code{kFailVerts}, centered at the stage knot $v_1$) and $\rho(K)$ lies in $P_0$. Testing $\rho(K)$ sequentially against $L_1, \ldots, L_{s-1}$ and $C_s$ yields three cases:
\begin{itemize}[leftmargin=1.5em]
  \item If $\rho(K)$ satisfies all layers and $C_s$, then $\rho(K) \subseteq \Pi(H_{s-1} \mathbin{+\!+} C_s)$.
  \item If $\rho(K)$ first fails some earlier layer $L_r$ ($1 \le r \le s-1$), then $K$ hits $C_s$'s $2$-segment failure chain while $\rho(K)$ hits $L_r$'s failure chain; a rectangular grid of branch-and-bound placement trees (the \code{b0Layers} jobs: $60$ jobs for $L_1$, and $4$ jobs for each subsequent layer $L_2, \ldots, L_{s-1}$) certifies an isometric placement $M(K) \subseteq \Pi(H_0 \mathbin{+\!+} F_s) \subseteq \Pi(H_{s-1} \mathbin{+\!+} C_s)$ (or refutes the box).
  \item If $\rho(K)$ passes every earlier layer $L_r$ and fails $C_s$, then both $K$ and $\rho(K)$ hit $C_s$'s $2$-segment failure chain; by symmetry $i \le j$, the $2 \times 2$ upper-triangular grid \code{rowsB1} ($3$ pairs: $(0,0)$, $(0,1)$, $(1,1)$) discharges all remaining configurations.
\end{itemize}
Chaining \code{verifyStage0\_sound} followed by four applications of \code{verifyTelescopedStage\_sound} (\code{GentleStageBound.lean}, \code{isoStageCover\_stageBaselineExclusion} through \code{isoStageCover\_stageGentlePositiveKnot}) proves unconditionally that every constant-width-$1$ body $K_0$ satisfies
\[
  \code{IsoStageCover}(\code{gentleAccumulatedStagePlanes},\, K_0),
\]
where \code{gentleAccumulatedStagePlanes} contains $139 + 32 + 3 + 30 + 2 + 2 + 2 + 2 = 212$ half-plane entries ($209$ distinct).

\section{Contact Systems, Polar-Cone Bounds, and Rotation Brackets}
\label{sec:contact-rotation}

To turn geometric case splits on a pair of failure segments $(I_K, I_{\rho(K)})$ into finite, exact integer certificates, we enclose five continuous real contact parameters on an integer grid of scale
\[
  S := 10^{10} \qquad (\code{gridS}).
\]

\subsection{The \texorpdfstring{$8$}{8}-point contact system and box contraction}

Every body $K$ inscribed in the regular hexagon touches each of the six hexagon edges $\{p : \langle p, e_m \rangle = 1/2\}$ ($m \in \{0,\ldots,5\}$) at some point in $K$. Because $K$ has constant width $1$, contacts on opposite hexagon edges satisfy $w_{\mathrm{opp}} = w - e_m$, so the six hexagon contacts depend on only three continuous parameters $t_1, t_2, t_4 \in [0, 1]$, while the failure-chain contact $q \in K \cap I_K$ and the reflected failure-chain contact $y = \rho(p) \in K \cap \rho(I_{\rho(K)})$ contribute two continuous parameters $t_0, t_3 \in [0, 1]$ (\code{exists\_validContactSystem} in \code{StageBootstrap.lean}). Lean scales these five continuous real parameters directly by $S$:
\[
  \sigma_i := S \cdot t_i \in [0, S] \qquad (i \in \{0, 1, 2, 3, 4\}),
\]
and indexes the eight contact points $w : \mathrm{Fin}\; 8 \to \R^2$ according to Table~\ref{tab:contacts}.

\begin{table}[ht]
\centering
\caption{Exact Lean indexing of the $8$-point contact system (\code{StageBootstrap.lean}, \code{KernelTypes.lean}).}
\label{tab:contacts}
\footnotesize
\begin{tabular}{@{}cclcl@{}}
\toprule
Index $m$ & Variable $\mathrm{var}(m)$ & Contact geometry & Antipodal partner & Role \\
\midrule
$0$ & $0$ ($\sigma_0$) & $q \in K \cap I_K$ & --- & $K$'s failure-chain contact \\
$1$ & $1$ ($\sigma_1$) & Hexagon edge $e_5$ & $w_7 = w_1 + e_2$ & Hexagon contact pair \\
$2$ & $2$ ($\sigma_2$) & Hexagon edge $e_3$ & $w_5 = w_2 + e_0$ & Hexagon contact pair \\
$3$ & $3$ ($\sigma_3$) & $\rho(p) \in K \cap \rho(I_{\rho(K)})$ & --- & $\rho(K)$'s failure-chain preimage \\
$4$ & $4$ ($\sigma_4$) & Hexagon edge $e_4$ & $w_6 = w_4 + e_1$ & Hexagon contact pair \\
$5$ & $2$ ($\sigma_2$) & Hexagon edge $e_0$ & $w_2 + e_0$ & Determined by $\sigma_2$ \\
$6$ & $4$ ($\sigma_4$) & Hexagon edge $e_1$ & $w_4 + e_1$ & Determined by $\sigma_4$ \\
$7$ & $1$ ($\sigma_1$) & Hexagon edge $e_2$ & $w_1 + e_2$ & Determined by $\sigma_1$ \\
\bottomrule
\end{tabular}
\end{table}

Formally, \code{ValidContactSystem segs K} $\sigma$ \code{w} (\code{SegmentBounds.lean}) requires $w_m \in K$ for all $m \in \mathrm{Fin}\; 8$ and bounds each coordinate of $w_m$ within error $2/S$ of the integer-approximated affine segment $\code{segs}(m)$ evaluated at the continuous real parameter $\sigma_{\mathrm{var}(m)}$. Separately, a \code{Box5} is a five-dimensional integer hyperrectangle $b : \mathrm{Fin}\; 5 \to \Z \times \Z$ (initialized to $\code{initBox5} = [0, S]^5$), and the predicate \code{InBox5} $\sigma$ \code{b} asserts $b_i^{\mathrm{lo}} \le \sigma_i \le b_i^{\mathrm{hi}}$ for all $i$. Only the box enclosures and certificate data are discrete; the geometric parameters $\sigma_i$ remain continuous real numbers throughout.

Inside a \code{Box5}, each \code{RuleWitness} attempts to derive a linear inequality $e \sigma_i + f \sigma_j \le c$ from either a pairwise diameter bound $\langle w_m - w_k, u \rangle \le \|u\|_2$ (adding conservative integer slack $4\|u\|_1$ before scaling by $S$) or a \code{ValidIntPlane} $(u_x, u_y, h)$ satisfied by $K$ (meaning $u_x(S p_0) + u_y(S p_1) \le h$ for all $p \in K$, adding slack $2\|u\|_1$ before scaling by $S$; \code{evalRuleWitness\_sound}). \code{contractWithSteps} applies a list of witnesses sequentially (safely skipping any invalid witness as a no-op, \code{contractWithSteps\_sound}); if any box interval becomes empty ($b_i^{\mathrm{lo}} > b_i^{\mathrm{hi}}$), the branch is refuted (\code{CertNode.empty}).

\subsection{Dual-Farkas polar-cone support bounds}

To certify rotated placements of $K$, we bound $S \cdot \supp_K(n)$ from above for unit vectors $n \in \R^2$ approximated on the $S$-grid by $(v_x, v_y) \in \Z^2$ with $|S n_0 - v_x| \le 2$ and $|S n_1 - v_y| \le 2$ (assuming $K \subseteq [-1, 1]^2$). Defined in \code{KernelTypes.lean} and proved sound in \code{SegmentBounds.lean}, \code{evalSupportUpper} returns an integer upper bound $U \in \Z$ satisfying $S \cdot \supp_K(n) \le U$ (\code{evalSupportUpper\_sound}) via two witness forms (\code{SupportWitness}):
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Direct-disk bound} (\code{directDisk m}): using $\diam(K) \le 1$ and contact $w_m \in K$, the endpoint projection \code{projSeg} (with integer slack $3\|v\|_1$, \code{projSeg\_sound}) yields
  \[
    U = S + 6 + \left\lceil \frac{\code{projSeg}(\code{segs}(m), b_{\mathrm{var}(m)}, v_x, v_y)}{S} \right\rceil.
  \]
  \item \emph{Two-plane polar-cone bound} (\code{polarCone srcA srcB}): given two valid integer planes $(u_a, h_a), (u_b, h_b)$ (drawn from \code{basePlanes}, \code{activePlanes}, or disk-planes around a contact $w_m$ via \code{evalPlaneSource\_sound}) with
  \[
    d = \det(u_a, u_b) > 0, \qquad \lambda_a = \det(v, u_b) \ge 0, \qquad \lambda_b = \det(u_a, v) \ge 0,
  \]
  Cramer's rule writes $d \cdot v = \lambda_a u_a + \lambda_b u_b$ and \code{evalSupportUpper} returns
  \[
    U = \left\lceil \frac{\lambda_a h_a + \lambda_b h_b}{d S} \right\rceil + 6,
  \]
  certifying $S \cdot \supp_K(n) \le U$ (equivalently $\supp_K(n) \le U/S$).
\end{enumerate}

\subsection{Rational Weierstrass rotations and bracketed placement leaves}

When a branch-and-bound leaf is not empty, \code{verifyPlacementLeaf} (\code{KernelTypes.lean}, proved sound by \code{verifyPlacementLeaf\_sound} in \code{PlacementVerifier.lean}) establishes that every $K$ in the box admits a rigid motion $M \in \Iso(\R^2)$ (depending on $K$) placing $M(K)$ into the $30$-plane \code{stageTarget} while preserving hexagon inscription. A \code{PlacementCert} supports two constructors: \code{fixed} (one of the $12$ hexagonal dihedral symmetries \code{mode : Fin 12} at $\tau = 0$, of which modes $1, 2, 4, 6, 8, 11$ reverse orientation) and \code{bracket} (continuous rotation parameterized by the Weierstrass half-angle tangent $\tau = \tan(\theta/2)$):
\[
  \code{turnCos}(\tau) = \frac{1 - \tau^2}{1 + \tau^2}, \qquad \code{turnSin}(\tau) = \frac{2\tau}{1 + \tau^2},
\]
with rotated direction $\code{rotTurnDir}(\tau, v) = R_{-\theta} v$ (clockwise by $\theta$, so $\code{rotTurnDir}(-\tau, v) = R_{\theta} v$). In \code{PlacementVerifier.lean}, the hexagon-centering mismatch function for the clockwise-rotated body $R_{-\theta} K$ uses the adjoint direction $\code{rotTurnDir}(-\tau, e_m) = R_{\theta} e_m$:
\begin{align*}
  \code{fHex}(K, \tau, m) &:= \supp_K(\code{rotTurnDir}(-\tau, e_m)) - \frac{1}{2} = \supp_{R_{-\theta} K}(e_m) - \frac{1}{2}, \\
  g_K(\tau) &:= \code{fHex}(K, \tau, 0) + \code{fHex}(K, \tau, 2) + \code{fHex}(K, \tau, 4).
\end{align*}

\begin{lemma}[Weierstrass chord interpolation; \code{RotationPlacement.lean}]
\label{lem:weierstrass-interp}
For all $a, b \in \R$ and $\lambda \in [0, 1]$ with $\tau = (1-\lambda)a + \lambda b$,
\begin{align*}
  &\bigl((1-\lambda)\code{turnCos}(a) + \lambda\code{turnCos}(b) - \code{turnCos}(\tau)\bigr)^2 \\
  &\qquad + \bigl((1-\lambda)\code{turnSin}(a) + \lambda\code{turnSin}(b) - \code{turnSin}(\tau)\bigr)^2
  \le \left(\frac{(b-a)^2}{2}\right)^2.
\end{align*}
Consequently, for any constant-width-$1$ body $K \subseteq \overline{B}(0, R)$ ($R = 1/\sqrt{3}$ for hexagon-inscribed bodies) and unit vector $v \in \R^2$,
\begin{align*}
  \Bigl|\supp_K(\code{rotTurnDir}(\tau, v)) &- \bigl((1-\lambda)\supp_K(\code{rotTurnDir}(a, v)) + \lambda\supp_K(\code{rotTurnDir}(b, v))\bigr)\Bigr| \\
  &\le R \cdot \frac{(b-a)^2}{2}.
\end{align*}
\end{lemma}

The first inequality (\code{turn\_chord\_interp\_sq\_le}) follows from the exact algebraic identity equating the left-hand side to $\bigl(2\lambda(1-\lambda)(b-a)^2\bigr)^2 / \bigl((1+a^2)(1+b^2)(1+\tau^2)\bigr)$ and the bounds $(1+a^2)(1+b^2)(1+\tau^2) \ge 1$ and $4\lambda(1-\lambda) \le 1$. For the second inequality (\code{supportFun\_rotTurnDir\_interp}), the upper bound combines sublinearity (convexity) of $\supp_K$ with its $R$-Lipschitz property, while the lower bound applies that upper bound to $-v$ and uses constant width $\supp_K(v) + \supp_K(-v) = 1$.

In \code{PlacementVerifier.lean}, rotation brackets are specified by integer ticks $x_0 < x_1 < \cdots < x_k \in \Z$ corresponding to real parameters $\tau_i = x_i / 32768$. On each cell $[x, y]$ (width $\tau_y - \tau_x = (y-x)/32768$), the integer chord tolerance is
\[
  T(x, y) := \left\lceil \frac{S (y - x)^2}{32768^2} \right\rceil = \left\lceil S (\tau_y - \tau_x)^2 \right\rceil.
\]
Opposite signs of $g_K$ at the bracket endpoints guarantee by the intermediate value theorem that \emph{each} $K$ in the box has a hexagon-inscribing root $\tau_* \in [\tau_i, \tau_{i+1}]$ in some cell $i$ (centered for a given dihedral mode by the exact linear shift \code{centerTrans} in \code{PlacementVerifier.lean} built from the three mode-indexed deviations $\code{fHex}(K, \tau_*, j)$, $\code{fHex}(K, \tau_*, j \pm 2)$, and $\code{fHex}(K, \tau_*, j \pm 4)$, with side-choice decompositions verified by \code{QuerySpecVerifier.lean}). Every cell $[x, y]$ in the bracket is certified either as:
\begin{itemize}[leftmargin=1.5em]
  \item \code{noRoot}: the integer mismatch enclosures at both endpoints have the same sign and stay strictly farther than $T(x, y)$ from $0$, ruling out any root $\tau_* \in [\tau_x, \tau_y]$; or
  \item \code{placed}: for a chosen hexagonal dihedral mode, every one of the $30$ target sides has endpoint shifted excess (\code{evalShiftedExcess}) strictly below $-2T(x, y)$, certifying that any root $\tau_* \in [\tau_x, \tau_y]$ places $M_{\tau_*}(K)$ so that it satisfies all $30$ target half-plane inequalities.
\end{itemize}
Recursively, \code{verifyCertNode\_sound} (\code{TreeVerifier.lean}) and \code{verifyCertNodeOptSym\_sound} (\code{GibbsBaseline.lean}) combine box contractions, variable bisections (\code{splitVar}), and hyperplane dichotomies (\code{splitPlane}: for $N \ge 0$, $\|u\|_2 \le N$, and $0 < M < SN$, constant width $1$ forces either $\code{ValidIntPlane}\; K\; u_x\; u_y\; M$ or $\code{ValidIntPlane}\; K\; (-u_x)\; (-u_y)\; (SN - M)$). On diagonal pairs $(i, i)$ of \code{verifyUpperTriGrid}, \code{useSym = true} activates the failure-contact symmetry $\sigma_3 \le \sigma_0$ (Table~\ref{tab:contacts}), whereas all off-diagonal pairs $(i < j)$ and rectangular B0 grids run with \code{useSym = false}. Although \code{PlacementCert} supports \code{fixed} leaves, the actual certified Stage~2--5 trees use exclusively \code{bracket} leaves ($0$ fixed leaves).

\section{Zero-Mathlib Streaming Kernel Acceleration and Five-Stage Metrics}
\label{sec:streaming}

Stage~1 ($612$ \code{decide +kernel} checks across $10$ files) runs directly through \code{verifyCertNodeOptSym} with \code{TreeCutHelpers}, and Stage~2 ($101$ \code{decide +kernel} checks in $1$ file) runs through \code{FastTreeCert}. As the corner cuts deepen in Stages~3--5, the branch-and-bound trees grow to tens of thousands of nodes, where algebraic inductive trees and signed-\code{Int}/dynamic-\code{Array} evaluators incur severe elaboration and kernel-reduction overhead.

To verify Stages~3--5 unconditionally inside Lean~4's kernel without \code{native\_decide} or external oracles, the formalization builds a verified specialization ladder:
\begin{align*}
  \code{TreeCutHelpers} &\to \code{FastTreeCert} \to \code{UltraTreeCert} \to \code{HyperTreeCert} \\
  &\to \code{TurboTreeCert} \to \code{BlitzTreeCert} \to \code{WarpTreeCert},
\end{align*}
coupled to an \code{Init}-only streaming bytecode verification layer:
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{\code{StreamTreeCert.lean} (1,750 lines, zero Mathlib imports).}
  Encodes each certificate subtree in reverse Polish notation (RPN) inside a \code{List Nat} stream whose words are packed under a $256$-bit ($32$-byte) unsigned hexadecimal convention and decoded by a byte-aligned cursor \code{BCur} (\code{decodeJNode}). Most inner arithmetic is shifted to nonnegative biased-\code{Nat} encodings ($B_{14} = 10^{14}$, $B_{28} = 10^{28}$, $B_{32} = 10^{32}$, $B_{40} = 10^{40}$, scale $S_{10} = 10^{10}$, sentinel $\mathrm{FAIL}_U = 10^{20}$) guarded by explicit range checks (\code{checkEndPtsNat}, \code{checkTickJ}, \code{checkConePlaneJ}, \code{checkQuerySpecNat}, \code{checkSideDeckNat}) to minimize signed-\code{Int} branching. Active and base planes are stored in fixed-capacity trees (\code{Deck4}, \code{Pool16}, \code{Pool32}, \code{BasePool128}, and bounded-depth prefix trees \code{PTreeJ}) so every lookup traverses a small bounded tree depth.
  \item \textbf{\code{StreamTreeFast.lean} (2,054 lines, imports only \code{StreamTreeCert}; zero Mathlib imports).}
  Introduces strict evaluation forcing combinators (\code{forceNat}, \code{forceInt}, \code{withBoxJ}, \code{withEndPtsNat}, \code{withConeValNat}) to curb lazy thunk accumulation during kernel WHNF reduction, and proves exact behavioral equivalence (\code{verifyStreamTreeFast\_eq}, with one-way soundness corollary \code{verifyStreamTreeFast\_ok}). In the actual Stage~3--5 shards (all $121$ shards plus the $3$ \code{*StreamCtx} modules are also \code{Init}-only), each large \code{JNode} is decomposed along a shallow explicit spine into RPN subtrees verified independently by \code{verifyJNodePathFastNoSd} via \code{decide +kernel}, recombined via \code{verifyJNodePathF\_join}, and closed into \code{verifyStreamJNode} via \code{verifyStreamJNodeFast\_intro}.
  \item \textbf{\code{StreamTreeBridge.lean} (5,091 lines, imports \code{WarpTreeCert}, \code{StreamTreeCert}, and Mathlib \code{Ring}/\code{Linarith}).}
  Proves \code{streamTree\_sound}, \code{streamTree\_root\_sound}, \code{streamJNode\_sound}, and \code{streamJNode\_root\_sound}: under explicit structural hypotheses (matching input translations \code{toSegsJ}/\code{toSideDeckNat}/\code{toBasePool128}/\code{toBoxJ}, active-plane correspondence, and list length $\le 4095$, discharged by \code{rfl} or \code{decide} in the \code{*Jobs.lean} modules), a \code{true} result from \code{StreamCert.verifyStreamTree} or \code{StreamCert.verifyStreamJNode} implies \code{TruthMines.LebesgueUniversalCovering.verifyWarpNode} holds on the translated tree, chaining down through \code{BlitzTreeCert}--\code{TreeCutHelpers} to \code{verifyCertNodeOptSym\_sound} and \code{verifyTelescopedStage\_sound}.
\end{enumerate}

Independent decoding of all $121$ pure-\code{Init} stream shards across Stages~3--5 confirms $3{,}689$ RPN bytecode subtrees ($455{,}932$ $256$-bit packed words) containing $211{,}835$ RPN-encoded nodes; together with $3{,}113$ explicit shard-spine split nodes and $363$ cut nodes in the \code{*Jobs.lean} files, Stages~3--5 discharge $215{,}311$ branch-and-bound tree nodes ($107{,}608$ bracketed placement leaves, $154$ empty leaves, $0$ fixed leaves, $299{,}379$ \code{placed} cells, and $32{,}557$ \code{noRoot} cells). Reconciling kernel checks: the $121$ stream shards account for $3{,}689$ \code{decide +kernel} proofs ($157 + 777 + 2{,}755$), while the surrounding \code{*Context}, \code{*Jobs}, and top-level \code{Stage*.lean} files add $552$ \code{decide +kernel} proofs ($67 + 132 + 353$) for stage-bootstrap, side-table, base-plane, and cut-glue obligations, giving $4{,}241$ total \code{decide +kernel} checks across Stages~3--5. Tables~\ref{tab:stages} and~\ref{tab:inventory} record the exact stage progression and package inventory.

\begin{table}[ht]
\centering
\caption{Geometric progression and kernel-check (\code{decide +kernel}) footprint across Stages~0--5. Half-plane counts list raw entries (distinct half-planes in parentheses). Stage~0 lists the $2$ proof-cone checks in \code{BaselineCertificates.lean} (\code{autoPlanes\_valid}, \code{prop10\_valid}), excluding the unused \code{finalStarPolygon\_valid}.}
\label{tab:stages}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}clcccr@{}}
\toprule
Stage & Module family & Added / Cumul.\ planes & Failure chain / knot $v_1$ & Files & Checks \\
\midrule
0 & \tcode{BaselineCertificates} & $139+32+3$ / $174$ ($171$) & Gibbs Prop.~10 + 2 waves & $1$ & $2^*$ \\
1 & \tcode{StageBaselineExclusion} & $30$ fan / $204$ ($201$) & $30$ segs (pure exclusion) & $10$ & $612$ \\
2 & \tcode{StageNegativeKnotAnchor} & $2$ cuts / $206$ ($203$) & $2$ segs, $(-0.047656, 0.544401)$ & $1$ & $101$ \\
3 & \tcode{StageDeepNegativeKnot} & $2$ cuts / $208$ ($205$) & $2$ segs, $(-0.046492, 0.544792)$ & $9$ & $224$ \\
4 & \tcode{StageSlightNegativeKnot} & $2$ cuts / $210$ ($207$) & $2$ segs, $(-0.045259, 0.545264)$ & $30$ & $909$ \\
5 & \tcode{StageGentlePositiveKnot} & $2$ cuts / $212$ ($209$) & $2$ segs, $(-0.043955, 0.545773)$ & $94$ & $3{,}108$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Exact inventory of \modpath{TruthMines.Results.LebesgueUniversalCovering} at commit \modpath{09167fbd0f75f7a8b9564748e30e8e0fe4a91f55}. Line counts report physical lines (including comments and blank lines); \code{decide +kernel} counts exclude comments (omitting one docstring mention in \code{TurboTreeCert.lean}).}
\label{tab:inventory}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Component & Lean files & Physical lines & \code{decide +kernel} \\
\midrule
Core definitions, geometry, and bootstrap & $8$ & $5{,}087$ & $3$ \\
Verifiers and kernel acceleration tower & $14$ & $23{,}335$ & $14$ \\
Stage~1 (\tcode{StageBaselineExclusion*}) & $10$ & $3{,}549$ & $612$ \\
Stage~2 (\tcode{StageNegativeKnotAnchor}) & $1$ & $1{,}411$ & $101$ \\
Stage~3 (\tcode{StageDeepNegativeKnot*}, $5$ shards) & $9$ & $5{,}195$ & $224$ \\
Stage~4 (\tcode{StageSlightNegativeKnot*}, $26$ shards) & $30$ & $22{,}143$ & $909$ \\
Stage~5 (\tcode{StageGentlePositiveKnot*}, $90$ shards) & $94$ & $76{,}293$ & $3{,}108$ \\
Polygon area, checkpoint, and top-level exports & $8$ & $1{,}680$ & $3$ \\
\midrule
\textbf{Total package} (\tcode{Questions.lean} outside proof cone) & $\mathbf{174}$ & $\mathbf{138{,}693}$ & $\mathbf{4{,}974}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Exact Rational Star-Triangulation Area Bound for the \texorpdfstring{$196$}{196}-Gon}
\label{sec:area}

Stage~5 certifies that every constant-width-$1$ body $K_0$ admits a rigid motion into $\Pi(\code{gentleAccumulatedStagePlanes})$, whose list contains $212$ rational half-plane entries ($209$ distinct: $3$ duplicates occur in \code{autoWavePrimary}, and $13$ distinct additional half-planes are inactive). We define
\[
  P_{196} := \code{gentleUniversalCoverPolygon} := \Pi(\code{gentleBoundingPlanes}),
\]
where \code{gentleBoundingPlanes} consists of $196$ distinct rational half-planes ordered counterclockwise around the origin. The one-way inclusion $\Pi(\code{gentleAccumulatedStagePlanes}) \cap [-1, 1]^2 \subseteq P_{196}$ (in fact, directly $\Pi(\code{gentleAccumulatedStagePlanes}) \subseteq P_{196}$, since every witness in \code{gentlePolySubsetWits} selects a single matching entry with weight $1$) is certified by \code{gentlePolySubset\_valid} via \code{verifyPolySubset\_sound}, yielding \code{inStageCover\_subset\_gentleUniversalCoverPolygon}. Closedness and convexity of $P_{196}$ follow from \code{isClosed\_polyOfHalfPlanes} and \code{convex\_polyOfHalfPlanes}.

To certify a strict upper bound on $\vol(P_{196})$ with zero floating-point error, \code{KernelTypes.lean} defines a single-pass list verifier \code{verifyLoopStar} (performing a linear number of rational edge checks in $N$), whose soundness is proved in \code{PlanarPolygonArea.lean} and \code{FinalPolygonArea.lean}.

\begin{proposition}[Star-triangulation area bound; \code{FinalPolygonArea.lean}]
\label{prop:star-area}
Let $H = [h_0, \ldots, h_{N-1}]$ ($N \ge 3$) be rational half-planes and $V = [v_0, \ldots, v_{N-1}] \subset \Q^2$ be rational points such that:
\begin{enumerate}[label=(\roman*)]
  \item for every $i \in \{0,\ldots,N-1\}$ (indices modulo $N$), the signed $2 \times 2$ determinant $D_i := \det(v_i, v_{i+1}) = v_{i,x} v_{i+1,y} - v_{i,y} v_{i+1,x}$ is strictly positive, $r(h_i) > 0$, and both $v_i, v_{i+1}$ lie on the boundary line $n_x(h_i) x + n_y(h_i) y = r(h_i)$;
  \item three indices $i_a, i_b, i_c \in \{0, \ldots, N-1\}$ and strictly positive rational weights $w_a, w_b, w_c > 0$ satisfy $w_a v_{i_a} + w_b v_{i_b} + w_c v_{i_c} = (0, 0)$;
  \item the exact rational shoelace sum satisfies $\frac{1}{2} \sum_{i=0}^{N-1} \det(v_i, v_{i+1}) < B$ for a rational bound $B \in \Q$.
\end{enumerate}
Then $\vol(\Pi(H)) < \operatorname{ENNReal.ofReal}(B)$ (\code{volume\_polyOfHalfPlanes\_lt\_of\_loop}).
\end{proposition}

\begin{proof}[Proof outline]
For any point $p \in \Pi(H)$, define $s_i := \det(v_i, p)$ for $i \in \{0, \ldots, N-1\}$. By bilinearity of $\det$ and hypothesis~(ii), $w_a s_{i_a} + w_b s_{i_b} + w_c s_{i_c} = 0$ with $w_a, w_b, w_c > 0$, so there exist indices $i_0, j_0$ with $s_{i_0} \ge 0$ and $s_{j_0} \le 0$. By cyclic sign change (\code{exists\_cyclic\_step\_nonpos} in \code{PlanarPolygonArea.lean}), there exists an index $i \in \{0, \ldots, N-1\}$ such that $s_i \ge 0$ and $s_{(i+1)\bmod N} \le 0$. Since $D_i = \det(v_i, v_{i+1}) > 0$, Cramer's rule gives
\[
  p = \alpha v_i + \beta v_{i+1}, \qquad \alpha := \frac{-s_{(i+1)\bmod N}}{D_i} \ge 0, \qquad \beta := \frac{s_i}{D_i} \ge 0.
\]
Evaluating $h_i$ on $p \in \Pi(H)$ using hypothesis~(i) gives $(\alpha + \beta) r(h_i) \le r(h_i)$, hence $\alpha + \beta \le 1$ because $r(h_i) > 0$. Thus $p \in T_i := \mathrm{mkLin2}(v_i, v_{i+1})(\mathrm{stdTri})$, where $\mathrm{stdTri} = \{(x,y) : x, y \ge 0,\; x + y \le 1\}$. Consequently $\Pi(H) \subseteq \bigcup_{i=0}^{N-1} T_i$ (without requiring the triangles $T_i$ to be pairwise disjoint). By Fubini's theorem (\code{volume\_stdTri}: $\vol(\mathrm{stdTri}) = 1/2$), the linear change-of-variables formula (\code{volume\_sector\_stdTri}: $\vol(T_i) = \frac{1}{2} D_i$), and finite subadditivity of Lebesgue measure,
\[
  \vol(\Pi(H)) \le \sum_{i=0}^{N-1} \vol(T_i) = \operatorname{ENNReal.ofReal}\!\left(\frac{1}{2} \sum_{i=0}^{N-1} \det(v_i, v_{i+1})\right) < \operatorname{ENNReal.ofReal}(B). \qedhere
\]
\end{proof}

In \code{GentleStagePolygonCheckpoint.lean}, \code{gentleStarPolygon\_valid} executes \code{verifyLoopStar} via \code{decide +kernel} on \code{gentleBoundingPlanes}, the $196$ rational vertices \code{gentleStarVerts}, the origin-enclosing triple $(i_a, i_b, i_c) = (102, 195, 67)$ with explicit positive integer weights, and the rational bound $B = 8440875 / 10000000$, yielding \code{volume\_gentleUniversalCoverPolygon\_lt}. Combining this bound with Stage~5's placement theorem via \code{isUniversalCover\_gentleUniversalCoverPolygon\_of\_stage} establishes all three parts of Theorem~\ref{thm:main} and all six public theorems exported in \code{Solution.lean}.

\begin{proposition}[Supplementary exact geometry of $P_{196}$; independent finite rational check]
\label{prop:exact-196}
Beyond the Lean~4 kernel upper bound $\vol(P_{196}) < 8440875/10000000$, direct exact rational arithmetic over \code{gentleBoundingPlanes} and \code{gentleStarVerts} verifies:
\begin{enumerate}[label=(\roman*)]
  \item all $196$ half-planes and all $196$ vertices are distinct, every vertex satisfies all $196$ half-plane inequalities ($38{,}416$ checks, $0$ violations) and all $212$ accumulated Stage~5 inequalities, and each vertex $v_i$ satisfies exact equality on $h_{i-1}$ and $h_i$ while satisfying strict inequality on all remaining $194$ half-planes;
  \item all $196$ consecutive edge turns satisfy $(v_i - v_{i-1}) \times (v_{i+1} - v_i) > 0$ and all $196$ origin determinants satisfy $\det(v_i, v_{i+1}) > 0$ with $0 \in \operatorname{int}(P_{196})$.
\end{enumerate}
Hence $P_{196}$ is a non-degenerate convex $196$-gon whose $196$ defining half-planes are all active and whose interior angles are all strictly less than $\pi$; its interior-disjoint star triangulation has exact rational area
\[
  \vol(P_{196}) = \frac{1}{2}\sum_{i=0}^{195} \det(v_i, v_{i+1}) = 0.8440874873544003953841371076868467\ldots
\]
(a reduced rational fraction with $5{,}259$-digit numerator and denominator).
\end{proposition}

\section{Formal Verification, Trust Boundary, and Declaration Map}
\label{sec:verification}

\subsection{Statement fidelity and trust boundary}

The six top-level claims in \code{Statement.lean} (proved in \code{Solution.lean}) are stated directly in terms of standard Mathlib definitions:
\begin{itemize}[leftmargin=1.5em]
  \item \code{Plane := EuclideanSpace} $\R$ \code{(Fin 2)} (standard Euclidean plane with $L^2$ metric);
  \item \code{IsDiameterAtMostOne S} meaning $\forall x \in S,\, \forall y \in S,\, \code{dist x y} \le 1$;
  \item \code{IsUniversalCover C} meaning $\forall S \subset \R^2,\; \code{IsDiameterAtMostOne S} \implies \exists f \in \Iso(\R^2),\; f(S) \subseteq C$ (quantifying over Mathlib's full isometry group \code{IsometryEquiv Plane Plane}, including reflections; reflections are actively used in \code{rhoMotion}, \code{verifyProp10\_sound}, and the $6$ orientation-reversing modes $1,2,4,6,8,11$ of \code{modeSpec});
  \item \code{Convex} $\R$ \code{C} and two-dimensional Lebesgue outer measure \code{MeasureTheory.volume};
  \item \code{lebesgueUniversalCoverConstant} $= \inf \{\vol(C) : \code{IsUniversalCover C}\}$ (Mathlib's \code{iInf} in \code{ENNReal}; existence of an area-minimizing cover is not asserted) and its convex restriction \code{convexLebesgueUniversalCoverConstant}.
\end{itemize}
All certificate streams and rational witness tables are embedded in the Lean source and checked inside Lean~4's trusted kernel; external certificate generators, floating-point searches, and LP solvers lie entirely outside the trusted computing base. Table~\ref{tab:trust} delineates precisely which claims in this paper are Lean~4 kernel-verified and which are supplementary finite rational checks.

\begin{table}[ht]
\centering
\caption{Trust-boundary separation between Lean~4 kernel-verified theorems and supplementary independent computations.}
\label{tab:trust}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.55\textwidth} >{\raggedright\arraybackslash}p{0.40\textwidth} @{}}
\toprule
Claim & Verification status \\
\midrule
Universal covering of all planar sets of diameter $\le 1$ (under full $E(2)$) & Lean~4 kernel (\tmodpath{Solution.lean}) \\
Convexity and closedness of $P_{196}$ & Lean~4 kernel (\tmodpath{PlanarPolygonArea.lean}, \tmodpath{GentleStagePolygonCheckpoint.lean}) \\
Strict area bound $\vol(P_{196}) < 8440875/10000000 = 0.8440875$ & Lean~4 kernel (\tmodpath{Solution.lean}) \\
Infimal bounds $L \le L_{\mathrm{conv}} < 0.8440875$, $L \le L_{\mathrm{conv}} < \text{Uyar}$, and $L < 8440935943/10^{10}$ & Lean~4 kernel (\tmodpath{Solution.lean}, \tmodpath{GentleStageBound.lean}) \\
All $196$ defining half-planes active, all interior angles $< \pi$, exact area equality (Prop.~\ref{prop:exact-196}) & Independent finite rational check ($38{,}416$ inequalities on \tmodpath{GentleStagePolygonCheckpoint.lean}; script outside paper bundle) \\
Decimal expansion digits, exact-area gaps, and shard/node statistics & Independent exact-rational / stream-decoding check on pinned Lean sources (script outside paper bundle) \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Auxiliary polygon in \code{BaselineCertificates.lean}]
\code{BaselineCertificates.lean} also contains a standalone star-polygon area check (\code{finalStarPolygon\_valid}) for a candidate list \code{finalBoundingPlanes} with area $< 844087/1000000$; that declaration is \emph{not} proved to be a universal cover and is unused by \code{MainBound.lean} and \code{Solution.lean}. The certified universal cover is \code{gentleUniversalCoverPolygon} (\code{gentleStarPolygon\_valid}, $\vol < 8440875/10000000$).
\end{remark}

\subsection{Independent verification and reproducibility}

A source audit across all $174$ Lean files (comments stripped) confirms:
\begin{itemize}[leftmargin=1.5em]
  \item $0$ occurrences of \code{sorry}, \code{admit}, custom \code{axiom}, \code{native\_decide}, \code{implemented\_by}, \code{extern}, \code{unsafe}, or \code{import all};
  \item $0$ imports from other \code{TruthMines.*} packages (the proof cone of \code{Solution.lean} consists of $173$ package modules built solely on Lean's \code{Init} and Mathlib);
  \item $4{,}974$ kernel-checked \code{decide +kernel} reductions across the package (excluding comments).
\end{itemize}
To reproduce the verification from scratch at pinned commit \modpath{09167fbd0f75f7a8b9564748e30e8e0fe4a91f55} (Lean \code{v4.35.0}, Mathlib \modpath{56a005855ea17e0b0958f73ec801ae140b0a1679}):
\begin{verbatim}
lake build TruthMines.Results.LebesgueUniversalCovering.Statement \
           TruthMines.Results.LebesgueUniversalCovering.Solution \
           TruthMines.Results.LebesgueUniversalCovering.Questions
python3 tools/verify_lean.py --compiled --require-compiled --json \
  TruthMines/Results/LebesgueUniversalCovering/Statement.lean \
  TruthMines/Results/LebesgueUniversalCovering/Solution.lean \
  TruthMines/Results/LebesgueUniversalCovering/Questions.lean
\end{verbatim}
All six public theorems in \code{Solution.lean} pass compiled verification depending exclusively on Lean's three standard axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Theorem-to-declaration correspondence}

Table~\ref{tab:correspondence} maps each mathematical result in this paper to its exact Lean~4 declaration in \modpath{TruthMines.Results.LebesgueUniversalCovering}.

{\footnotesize
\begin{longtable}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.37\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} @{}}
\caption{Correspondence between paper results and Lean~4 declarations in \modpath{TruthMines.Results.LebesgueUniversalCovering}.}
\label{tab:correspondence}\\
\toprule
Paper result & Lean~4 declaration & File \\
\midrule
\endfirsthead
\toprule
Paper result & Lean~4 declaration & File \\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{\footnotesize\itshape Continued on next page} \\
\endfoot
\bottomrule
\endlastfoot
Def.~\ref{def:universal-cover}: universal cover & \tcode{IsUniversalCover} & \tmodpath{Statement.lean} \\
Def.~\ref{def:universal-cover}: covering constants & \tcode{lebesgueUniversalCoverConstant}, \tcode{convexLebesgueUniversalCoverConstant} & \tmodpath{Statement.lean} \\
Thm.~\ref{thm:main}(1): closedness & \tcode{isClosed\_polyOfHalfPlanes} & \tmodpath{PlanarPolygonArea.lean} \\
Thm.~\ref{thm:main}(1)--(2): convex cover & \tcode{exists\_convex\_universal\_cover\_lt\_gentle\_bound} & \tmodpath{Solution.lean} \\
Thm.~\ref{thm:main}(3): $L < 0.8440875$ & \tcode{lebesgueUniversalCoverConstant\_lt\_gentle\_bound} & \tmodpath{Solution.lean} \\
Thm.~\ref{thm:main}(3): $L_{\mathrm{conv}} < 0.8440875$ & \tcode{convexLebesgueUniversalCoverConstant\_lt\_gentle\_bound} & \tmodpath{Solution.lean} \\
Thm.~\ref{thm:main}(3): beats Uyar~\cite{Uyar2026} & \tcode{lebesgueUniversalCoverConstant\_lt\_uyar\_bound}, \tcode{convexLebesgueUniversalCoverConstant\_lt\_uyar\_bound} & \tmodpath{Solution.lean} \\
Thm.~\ref{thm:main}(3): below $8440935943/10^{10}$ & \tcode{lebesgueUniversalCoverConstant\_lt\_gibbs\_bound} & \tmodpath{Solution.lean} \\
Prop.~\ref{prop:cw-completion}: constant-width superset & \tcode{exists\_constantWidthOne\_superset} & \tmodpath{ConstantWidthCompletion.lean} \\
Prop.~\ref{prop:cw-completion}: cover equivalence & \tcode{isUniversalCover\_iff\_forall\_constantWidthOne} & \tmodpath{ConstantWidthCompletion.lean} \\
Prop.~\ref{prop:pal-bbg}(1): P\'al hexagon & \tcode{exists\_inscribed\_regularHexagon}, \tcode{zero\_mem\_of\_inscribed\_regularHexagon}, \tcode{norm\_le\_inv\_sqrt\_three\_of\_inHexagon} & \tmodpath{SlantedOctagon.lean}, \tmodpath{GibbsBaseline.lean}, \tmodpath{RotationPlacement.lean} \\
Prop.~\ref{prop:pal-bbg}(2): slanted octagon & \tcode{exists\_inscribed\_slantedOctagon} & \tmodpath{SlantedOctagon.lean} \\
Sec.~\ref{sec:stages}: two-wave envelope & \tcode{verifyAutoPlanes\_sound}, \tcode{autoPlanes\_valid} & \tmodpath{StageBootstrap.lean}, \tmodpath{BaselineCertificates.lean} \\
Sec.~\ref{sec:stages}: starting cover $P_0$ & \tcode{verifyProp10\_sound}, \tcode{prop10\_valid} & \tmodpath{StageBootstrap.lean}, \tmodpath{BaselineCertificates.lean} \\
Sec.~\ref{sec:stages}: ray-crossing chains & \tcode{verifyChainCrossing\_sound}, \tcode{verifyFirstFailureChain\_sound} & \tmodpath{GibbsBaseline.lean}, \tmodpath{StageBootstrap.lean} \\
Sec.~\ref{sec:stages}: Stage~1 exclusion & \tcode{verifyStage0\_sound}, \tcode{baselineStage\_valid} & \tmodpath{StageBootstrap.lean}, \tmodpath{StageBaselineExclusion.lean} \\
Sec.~\ref{sec:stages}: Stages~2--5 bootstrap & \tcode{verifyTelescopedStage\_sound}, \tcode{isoStageCover\_stageGentlePositiveKnot} & \tmodpath{StageBootstrap.lean}, \tmodpath{GentleStageBound.lean} \\
Sec.~\ref{sec:contact-rotation}: $8$-contact system & \tcode{ValidContactSystem}, \tcode{exists\_validContactSystem} & \tmodpath{SegmentBounds.lean}, \tmodpath{StageBootstrap.lean} \\
Sec.~\ref{sec:contact-rotation}: polar-cone support & \tcode{evalSupportUpper\_sound} & \tmodpath{SegmentBounds.lean} \\
Lem.~\ref{lem:weierstrass-interp}: Weierstrass chord & \tcode{turn\_chord\_interp\_sq\_le}, \tcode{supportFun\_rotTurnDir\_interp} & \tmodpath{RotationPlacement.lean} \\
Sec.~\ref{sec:contact-rotation}: placement leaves & \tcode{verifyPlacementLeaf\_sound}, \tcode{verifyCertNodeOptSym\_sound} & \tmodpath{PlacementVerifier.lean}, \tmodpath{GibbsBaseline.lean} \\
Sec.~\ref{sec:streaming}: streaming bridge & \tcode{verifyStreamTreeFast\_eq}, \tcode{verifyStreamJNodeFast\_intro}, \tcode{streamJNode\_root\_sound}, \tcode{streamTree\_sound} & \tmodpath{StreamTreeFast.lean}, \tmodpath{StreamTreeBridge.lean} \\
Prop.~\ref{prop:star-area}: star-polygon area & \tcode{volume\_polyOfHalfPlanes\_lt\_of\_loop} & \tmodpath{FinalPolygonArea.lean} \\
Sec.~\ref{sec:area}: $196$-gon certificate & \tcode{gentlePolySubset\_valid}, \tcode{gentleStarPolygon\_valid}, \tcode{volume\_gentleUniversalCoverPolygon\_lt} & \tmodpath{GentleStagePolygonCheckpoint.lean} \\
\end{longtable}
}

\section{Frontier Questions in \texorpdfstring{\code{Questions.lean}}{Questions.lean}}
\label{sec:frontier}

The companion module \code{Questions.lean} (written at the time of our 12 December 2026 formalization) registers four follow-up propositions beyond Theorem~\ref{thm:main}:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Sub-$0.844087$ upper bound} (\tmodpath{LebesgueUniversalCoverBelow0844087Question}): $L < 844087/1000000 = 0.844087$. \textbf{Status: subsequently settled affirmatively.} As noted in Section~\ref{sec:intro}, G.~Du's 19 December 2026 Lean~4 formalization~\cite{Du2026} (\code{PALOMAR-2026-12-19-000173} v1, refining Gu~\cite{Gu2026}) directly proves $L_{\mathrm{conv}} < 16881627/20000000 = 0.84408135$, which combined with the general inequality $L \le L_{\mathrm{conv}}$ yields $L < 0.84408135 < 0.844087$.
  \item \emph{Sub-$0.844$ upper bound} (\tmodpath{LebesgueUniversalCoverBelow0844Question}): does $L < 844/1000 = 0.844$ hold? (Open.)
  \item \emph{Convexity of optimal covers} (\tmodpath{LebesgueUniversalCoverConvexEqualsGeneralQuestion}): does $L_{\mathrm{conv}} = L$? (Open.)
  \item \emph{Lower bound at $0.84$} (\tmodpath{LebesgueUniversalCoverLowerBound084Question}): does $L \ge 84/100 = 0.84$ hold for arbitrary (nonconvex) planar universal covers? (Open.)
\end{enumerate}

\bibliographystyle{plain}
\bibliography{references}

\end{document}